\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,vmargin=.95in,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A Power Saving for Exact Distance Preservers in Weighted Directed Graphs},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfborder={0 0 0},
  linkbordercolor={0 0 0},citebordercolor={0 0 0},urlbordercolor={0 0 0}
}
\newtheorem{mainresult}{Theorem}

\newtheorem{tablelemma}{Lemma}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textup{doi:}\nolinkurl{#1}}}
\title{A Power Saving for Exact Distance Preservers\\
       in Weighted Directed Graphs}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 28, 2026}

\begin{document}
\maketitle
\vspace{-1.2em}

\begin{abstract}
For \(p\) prescribed ordered pairs in an \(n\)-vertex directed
multigraph with nonnegative real arc lengths, how many arcs can
an inclusion-minimal exact distance preserver have?
We prove a bound of \(O(n^{75/68})\) for \(p=O(\sqrt n)\).
For \(p\le n\) a general bound gives
\(O(n+n^{2/3}p^{5/6}+n^{7/9}p^{2/3})\) arcs.
A common perturbation makes the arc lengths positive and selects
a unique shortest path for each reachable demand. On the first
selected path to use an arc, we record the head of that arc.
Two paths read their common records in opposite orders, so these
records lie on a line in the perturbed roundtrip metric. By
grouping paths and retaining disjoint triples of their labels at
several scales, we bound the number of vertices that carry many
labels.
For \(\sqrt n\le p\le n^2\), a separate argument using truncated
relative entropy and a cyclic coupling gives
\(O(n\sqrt p\,(\sqrt p/n)^{2\gamma})\) arcs,
where \(\gamma=2^{-65536}\). At \(p=n\) this yields
\(O(n^{3/2-\gamma})\) arcs.
\end{abstract}

\section{Results and context}\label{sec:result}

Let \(G=(V,E)\) be a finite directed multigraph with \(n\ge1\)
vertices and nonnegative real arc lengths. Loops and parallel arcs
are allowed. Write \(d_G(x,y)\) for the minimum length of a walk
from \(x\) to \(y\), with value \(+\infty\) if \(y\) is unreachable
from \(x\). The empty walk has length zero.
For a set \(\mathcal P\subseteq V\times V\) of \(p\) demands,
an \emph{exact distance preserver} is a spanning subgraph with
the inherited lengths and the same distances as \(G\) on
\(\mathcal P\). It is \emph{inclusion-minimal} if deleting any
one of its arcs destroys this property. Such a preserver exists
by successive deletion. Write \(m\) for the number of arcs of
any such preserver. For \(p=0\) we have \(m=0\).

\begin{mainresult}\label{thm:multiscale}
For every real \(K\ge1\),
\begin{equation}\label{eq:square}
            p\le K\sqrt n \quad\Longrightarrow\quad
            m\le 2^{130}K n^{75/68}.
\end{equation}
More generally, for \(1\le p\le n^2\) put
\[
 A_j=3-2^{1-j},\qquad B_j=5-(j+2)2^{1-j},\qquad
 D=\max\left\{1,\sup_{j\ge1}
              \left(\frac{p^{A_j}}{n}\right)^{1/B_j}\right\},
\]
where the supremum is over integers. Then
\begin{equation}\label{eq:general}
                         m\le 2^{130}nD .
\end{equation}
In particular,
\begin{equation}\label{eq:short}
 m=O\!\left(n+n^{2/3}p^{5/6}+n^{7/9}p^{2/3}\right)
                    \qquad (p\le n).
\end{equation}
\end{mainresult}

At \(p=\sqrt n\) the fourth term attains the supremum and
\(D=n^{7/68}\). Thus the full estimate~\eqref{eq:general} gives
\eqref{eq:square} with \(K=1\), whereas~\eqref{eq:short} gives
\(O(n^{10/9})\) at this demand size. There is no restriction on
the aspect ratio or the number of distinct lengths.

We also give two complementary bounds. The first has a smaller
constant and a short proof. The second saves a power even for
linearly many demands, where~\eqref{eq:general} gives only
\(O(n^{3/2})\).

\begin{theorem}\label{thm:full}
Let \(1\le p\le n^2\) and put
\(\Delta=n/\sqrt p\) and \(\gamma=2^{-65536}\). Then
\begin{align}
 m &\le 64\max\{n,(np)^{3/4},p\sqrt n\}
                  &&(1\le p\le n^2), \label{eq:sparse}\\
 m &\le 8n\sqrt p\,\Delta^{-2\gamma}
                  &&(\sqrt n\le p\le n^2). \label{eq:dense}
\end{align}
\end{theorem}

For \(p\le n\), \(p\sqrt n\le(np)^{3/4}\), so~\eqref{eq:sparse}
gives \(O(n+(np)^{3/4})\) arcs. In~\eqref{eq:dense} the gain
over \(n\sqrt p\) is a factor of \(\Delta^{2\gamma}\), since
\(\Delta^{-2\gamma}=(p/n^2)^\gamma\). Since \(\Delta\ge1\),
replacing the gain by \(\Delta^\gamma\) gives the weaker estimate
\(m=O(n^{1-\gamma}p^{(1+\gamma)/2})\).
For \(p=\Theta(n^a)\) with \(1\le a<2\), the saving in the
exponent of \(n\) from~\eqref{eq:dense} is \((2-a)\gamma\).
In particular, the saving at \(p=n\) is positive but extremely small.

The bounds apply to the same preserver. For use in the applications,
Theorem~\ref{thm:full} gives, for \(1\le p\le n^2\),
\begin{equation}\label{eq:global}
 m=O\!\left(n+\min\{(np)^{3/4}+p\sqrt n,\
                             n\sqrt p\,\Delta^{-2\gamma}\}\right).
\end{equation}
Indeed, for \(p\le\sqrt n\),
\((np)^{3/4}/(n\sqrt p)=(p/n)^{1/4}\le n^{-1/8}
\le\Delta^{-2\gamma}\).
It follows that the worst-case ratio \(m/(n\sqrt p)\) tends to zero
along a sequence \(n\to\infty\) exactly when \(p\to\infty\) and
\(p=o(n^2)\). For the first condition, a directed path with its
endpoint demand forces every arc even after we pad the demand set
to size \(p\). For the second, take a complete unit-length digraph
and select nonloop pairs first. Each such pair forces its own arc.

\subsection{Comparison with earlier bounds}

Coppersmith and Elkin~\cite{ce06} proved that a linear number of
edges suffices for \(O(\sqrt n)\) demands in weighted undirected
graphs. For weighted digraphs, the classical existence bounds are
\(O(n\sqrt p)\) and Bodwin's \(O(n+n^{2/3}p)\)
\cite[Table~1 and Theorem~1]{bodwin}.
For unit-length digraphs, Hoppenworth, Xu and Xu
\cite[Theorem~5.1]{hxx} proved that
\(\widetilde O(n+n^{5/6}p^{2/3})\) arcs suffice, where the tilde
suppresses logarithmic factors. In each of these graph classes,
an existence bound also applies to every inclusion-minimal
preserver. As Green-Maimon and Parter
\cite[discussion following Theorem~1.2]{gp} observe, taking the
preserver itself as input leaves no proper subgraph that preserves
all the demanded distances.

At \(p=\Theta(\sqrt n)\) both Bodwin's bound and the unit-length
bound have exponent \(7/6\). The one-step diameter argument
in~\eqref{eq:sparse} gives \(9/8\). The gains in~\eqref{eq:square}
are therefore
\[
           \frac76-\frac{75}{68}=\frac{13}{204},
           \qquad
           \frac98-\frac{75}{68}=\frac3{136}.
\]

The improvement extends across the sparse range. For
\(p=\Theta(n^a)\) with fixed \(1/3<a<1\), the exponent
\(3(1+a)/4\) in~\eqref{eq:sparse} is smaller than
\(2/3+a\) and \(5/6+2a/3\) by \((3a-1)/12\) and
\((1-a)/12\), respectively. The two nonlinear terms
in~\eqref{eq:short} improve further, since
\[
 \tfrac34(1+a)-(\tfrac23+\tfrac56a)=\tfrac{1-a}{12},
 \qquad
 \tfrac34(1+a)-(\tfrac79+\tfrac23a)=\tfrac{3a-1}{36}.
\]
Both differences are positive, and \(3(1+a)/4>1\).

Hoppenworth, Xu and Xu also give a reduction from weighted
undirected preservers~\cite[Theorem~1.4]{hxx}. Substituting a
hypothetical \(O(n+(np)^{2/3})\) weighted undirected bound in that
reduction would give the order of~\eqref{eq:sparse}.
The \(O(n+(np\log n)^{2/3})\) bound of Green-Maimon and
Parter~\cite[Theorem~1.2]{gp} holds for every inclusion-minimal
preserver of an unweighted undirected graph. The reduction
requires a bound that also allows nonuniform edge lengths.
Dropping the orientations of a digraph can shorten a demanded
distance.

\subsection{What shortest paths contribute to the count}

A consistent family uses the same subpath between two vertices
met in the same order. Its union in a digraph can have
\(\Theta(\min\{n+n^{2/3}p,n\sqrt p\})\) arcs
\cite[Theorem~1.2 and Open Question~1]{hxx}. Bodwin, Hoppenworth
and Trabelsi~\cite[Theorem~11]{bht} determined the corresponding
extremal bound for lists in which no ordered pair occurs twice.
If every arc has length zero, every path is shortest.
We use uniqueness under a common perturbation.

A bidirected path illustrates the difficulty. Its two endpoint
demands in opposite directions force every arc. The paths meet
at every vertex, yet no two meetings occur in the same order.
In general, mark the head of each arc on the first path that
uses it. Common marks on two paths occur in reverse order.
Hoppenworth, Xu and Xu use the same order argument for edge-disjoint
paths and for branching events~\cite[Claim~4.1 and Definition~5.15
in Section~5.5]{hxx}. The marks let us apply it even when paths
share arcs. The roundtrip distance makes the common marks a subset
of a line.
If both paths have anchors in a small region, two triangle
inequalities bound the span of all their common marks beyond
the anchors. Section~\ref{sec:diameter} uses this fact once to
prove~\eqref{eq:sparse}.

To improve the exponent, we must count many occurrences of a
\emph{specified} path label. One triple of labels at a vertex
may account for only a small fraction of the paths recorded there.
In Section~\ref{sec:multi} we split the labels into two classes.
On the same set of vertices, the earlier labels supply disjoint
triples and the later labels bound the number of vertices in
small balls. Keeping one label fixed through two changes of
triple produces the square in a recurrence for this number.
Applying the recurrence across nested balls gives
Theorem~\ref{thm:multiscale}.

For \(p\) near or above \(n\), two paths need not have many
common marks. Switching paths at a mark can preserve aggregate
arc loads, but each walk must return to its own destination.
For a simple system of at least two paths, Bodwin
\cite[Theorem~3.5]{bodwinflow} proved that some choice of real arc
lengths makes each path uniquely shortest exactly when the associated
multicommodity flow is rigid. Here the difficulty is to construct a
different routing with the same loads.
Sections~\ref{sec:selection}--\ref{sec:rerouting} use truncated
relative entropy to choose a path distribution and couple three
windows of switches to prove~\eqref{eq:dense}.
Sections~\ref{sec:extensions} and~\ref{sec:fault} treat extensions,
lower bounds and applications to single failures.

\section{Counting arcs by their owners}\label{sec:records}

Fix an inclusion-minimal preserver. The union of one shortest path
per reachable demand inside it preserves every demanded distance.
Minimality therefore forces the union to contain every arc.

We perturb lengths only inside this preserver.
Number the arcs by distinct nonnegative integers \(e\). Replace each
length \(w_e\) by \(w_e+\varepsilon 2^e\), where \(\varepsilon>0\)
is small enough to preserve all strict comparisons between simple
paths with common endpoints. This is possible by finiteness.
The new lengths are positive, so a shortest walk is simple. Two
different simple paths with the same endpoints have different arc
sets, which the binary sums distinguish. In the original lengths
we can delete cycles without increasing cost. Each reachable pair thus
has a unique shortest walk for the perturbed lengths, still shortest
for the original lengths. Every subpath is the unique minimizer for
its own endpoints, by substitution. Write \(\rho\) for the perturbed distance.

Order the demands arbitrarily. For each reachable demand \(i\) take
the chosen path \(\pi_i\). Assign each arc to the earliest path
using it. In traversal order, record on \(L_i\) the head of every
arc assigned to \(i\). A visit to a vertex need not give a record.
Unreachable and trivial demands have empty lists. Each list has
distinct entries and \(m=\sum_i |L_i|\).

\begin{lemma}\label{lem:records}
An ordered pair of distinct vertices occurs on at most one list.
Two lists see their common entries in opposite orders, and three
distinct lists have at most one entry in common. These assertions
persist after arbitrary erasures of records.
For \(U\subseteq V\), put \(u=|U|\) and \(r_i(U)=|L_i\cap U|\). Then
\begin{equation}\label{eq:count}
 \sum_i\binom{r_i(U)}2\le u(u-1),\qquad
 \sum_{i:\,r_i(U)\ge2}r_i(U)^2\le4u^2 .
\end{equation}
\end{lemma}

\begin{proof}
If \(x,y\) occurred in that order on two lists, the paths would
share the unique shortest subpath from \(x\) to \(y\). Each list
records \(y\) only if it owns the last arc of this subpath, which
cannot have two owners. This proves the order assertions since
among three orders on two vertices at least two coincide.
Count ordered pairs in \(U\), then use \(r^2\le4\binom r2\)
for integers \(r\ge2\).
\end{proof}

The two classical counts take a short form for these lists
\cite[Appendix~D.1, Theorems~78 and~79]{bht}. Separating singletons
and applying Cauchy--Schwarz to~\eqref{eq:count} gives
\begin{equation}\label{eq:elementary}
                   m\le p+2n\sqrt p\le3n\sqrt p .
\end{equation}
If \(c_v\) lists contain \(v\), then
\(\sum_v\binom{c_v}{3}\le\binom p3\).
Using \(\max\{c_v-2,0\}^3\le6\binom{c_v}{3}\) and
H\"older's inequality yields \(m\le2n+n^{2/3}p\).
We will use the restriction on triples locally, at the meetings
of two particular lists.

\section{Descent in roundtrip diameter}\label{sec:diameter}

Define \(R(x,y)=\rho(x,y)+\rho(y,x)\), possibly infinite.
This is a metric in each strongly connected component and is
infinite across components. On the records
common to two lists, \(R\) is a distance along a line. Indeed the
two opposite orders give shortest subpaths in both directions.
Thus even without any anchors, for common records \(x_1,\ldots,x_t\)
in the order of the first list,
\[
 R(x_i,x_k)=\sum_{\ell=i}^{k-1} R(x_\ell,x_{\ell+1})<\infty
                         \qquad(1\le i<k\le t).
\]
The next lemma controls how much of this line can lie beyond
two prescribed records.

\begin{lemma}[Anchored meetings]\label{lem:anchors}
Let \(a,b\) be records on two different lists, respectively, with
\(R(a,b)<\infty\). Let \(x_1,\ldots,x_t\), \(t\ge2\), be common
records weakly after the respective anchors, in order on the first
list. Then
\begin{equation}\label{eq:anchor}
 \sum_{j=1}^{t-1}R(x_j,x_{j+1})=R(x_1,x_t)\le R(a,b).
\end{equation}
The same assertion holds for two prefixes read backwards.
\end{lemma}

\begin{proof}
The second path meets \(x_t,\ldots,x_1\) in that order. Shortest
subpaths give the equality, also for any consecutive subinterval.
Comparing the routes from the two anchors gives
\begin{align*}
 \rho(a,x_1)+\rho(x_1,x_t)&=\rho(a,x_t)\le \rho(a,b)+\rho(b,x_t),\\
 \rho(b,x_t)+\rho(x_t,x_1)&=\rho(b,x_1)\le \rho(b,a)+\rho(a,x_1).
\end{align*}
Adding cancels both initial segments. For prefixes, reverse every
arc and path. Retain the marks at their original vertices and read
them in reverse order. Reversal transposes \(\rho\)
and leaves \(R\) unchanged.
\end{proof}

The common side matters. On a bidirected line, take paths in
opposite directions, each entering the line from a private source
at its end. Both lists then record every vertex of the line.
With both anchors at the midpoint, one suffix and the other prefix
can share half the line even though the anchors have distance zero.

\begin{proof}[Proof of \eqref{eq:sparse}]
Suppose \(m>64\max\{n,(np)^{3/4},p\sqrt n\}\). In the incidence
table with rows \(L_i\) and columns \(v\in V\), repeatedly delete
any row of size less than \(L\) or column of size less than \(h\), where
\[
                 L=\frac{m}{4p},\qquad h=\frac{m}{4n}.
\]
Each kind of deletion costs at most \(m/4\) entries in total. In
the remaining table every row has at least \(L\) records and each
used vertex lies on at least \(h\) rows. The paths are unchanged.
Set
\[
                 q=\lceil16n/L\rceil,\qquad k=L^2/(8n).
\]
Here \(h>16\), \(16\sqrt n<L\le n\), \(k>32\) and \(q\le17n/L\).
Since \(hL^3=m^4/(256np^3)>65536n^2\), we have
\begin{equation}\label{eq:recover}
                  (h-2)k/4\ge hL^2/(64n)\ge q .
\end{equation}

\emph{Finding two rows.}
Take \(r\) rows, possibly restricting their records further, each
with at least \(b\) remaining entries. If the column counts \(c_v\)
have sum \(T\ge2n\), then \(r\ge2\) and
\[
   \sum_v\binom{c_v}2\ge (T^2/n-T)/2\ge T^2/(4n).
\]
Dividing by \(\binom r2\) and using \(T\ge rb\) gives two rows
with at least \(b^2/(2n)\) common entries.
At any \(t\) common entries of two rows, at least \((h-2)t\)
\emph{different} other rows of the full pruned table occur.
We count these rows in that table even when the two rows under
comparison have been restricted to one side of an anchor.
A repetition would put two entries on the same three rows,
contrary to Lemma~\ref{lem:records}.

\emph{Choosing anchors.}
Apply the count to the whole pruned table, with \(b=L\) and
\(T\ge m/2>2n\). Two rows share at least \(k\) records.
Their common records have finite \(R\)-diameter by the opposite
orders, and they meet at least \(q\) rows by~\eqref{eq:recover}.
Among all vertex sets meeting at least \(q\) rows at records,
choose one of minimum \(R\)-diameter \(H\). The minimum exists
and is finite. Choose \(q\) such rows and an anchor in the set
on each row.

On each row, one of the two sides of the anchor, counting the
anchor itself, contains at least \(L/2\) records. At least \(q/2\)
rows have the same choice of side. Their chosen sides contain at
least \(qL/4\ge4n\) entries in total. The count with \(b=L/2\)
gives two rows with \(t\ge k\) common records on those sides.

\emph{Decreasing the diameter.}
Read the two sides away from their anchors \(a,b\).
The first and last meetings are distinct. By~\eqref{eq:anchor},
\(0<R(x_1,x_t)\le R(a,b)\le H\), using positivity of the perturbed
lengths. Put \(x_j\) at position \(R(x_1,x_j)\) in \([0,H]\).
The distance between any two marks is the difference of their
positions in increasing order. Partition the interval into four
parts of length \(H/4\), assigning each boundary point once.
Some part contains at least \(t/4\) records. They meet at least
\((h-2)t/4\ge q\) other rows but have diameter at most \(H/4<H\).
This contradicts minimality.
\end{proof}

The scale \((np)^{3/4}\) comes from recovering order \(n/L\)
rows from order \(hL^2/n\) incidences. The argument also needs
two distinct meetings, which accounts for the condition on
\(L/\sqrt n\) and hence the term \(p\sqrt n\).

\section{Disjoint triples at several scales}\label{sec:multi}

Here we prove Theorem~\ref{thm:multiscale}. Think of a list as a
row of the table and its index as its label. At each vertex the
labels present are the rows recording that vertex. A restriction
may delete rows, vertices or individual incidences. The underlying
paths and the roundtrip metric stay fixed, so
Lemmas~\ref{lem:records} and~\ref{lem:anchors} continue to apply.

\subsection{A bound for high multiplicities}

Suppose \(N\) vertices each carry \(d\) labels drawn from \(P\)
rows. Put \(r=P/d\). Grouping the rows in sets of order \(r\)
gives \(O(dr^2)\) pairs within groups. We will select
\(\Omega(Nd)\) triples, each within one group. Thus the number
of occurrences to seek per pair is of order \(N/r^2\).
Starting with one label and changing its partners twice will
square this quantity. We will compare the result with a bound
on the same counting problem with only \(O(r)\) rows. The
following product is chosen for precisely this change of parameters.

For real \(P\ge1\) and \(d>1\), put
\[
 w_1=2,\qquad w_i=2^{1-i}\quad(i\ge2),\qquad
 F(P,d)=\prod_{i\ge1}\max\{1,P/d^i\}^{w_i}.
\]
All but finitely many factors are one. Summing the weights and
their first moments gives
\[
       \sum_{i=1}^j w_i=A_j,\qquad
       \sum_{i=1}^j i w_i=B_j,
\]
as is seen by taking successive differences in the formulas of
Theorem~\ref{thm:multiscale}. Their limits are \(3\) and \(5\).
The untruncated partial products therefore give
\(F(P,d)\ge P^3/d^5\). We will use
\begin{align}
 F(u,d)&\le (u/v)^2 F(v,d)
                         &&(d\le u\le v),\label{eq:ratio}\\
 F(bP,d/c)&\le b^3 c^5 F(P,d)
                         &&(b,c\ge1,\ d/c>1),\label{eq:rescale}\\
 F(P,d)^2&=r^4\,\frac{F(r,d)}{\max\{1,r/d\}}
                         &&(r=P/d\ge1).\label{eq:shift}
\end{align}
For~\eqref{eq:ratio}, the first factor gives the displayed ratio
and all later factors are monotone in the row count.
In~\eqref{eq:rescale}, the base of factor \(i\) increases by a
factor at most \(bc^i\). For~\eqref{eq:shift}, remove \(r^4\)
from the square and shift the indices by one. The weight on
\(\max\{1,r/d\}\) becomes one, whereas it is two in \(F(r,d)\).
All later weights agree.

\begin{tablelemma}\label{lem:multiplicity}
In any restriction with at most \(P\) rows, suppose each of the
\(N\) retained vertices has at least \(d\) distinct labels, where
\(P\ge d\ge3\) are integers. Then
\begin{equation}\label{eq:table}
                      N\le C F(P,d),\qquad C=2^{256}.
\end{equation}
\end{tablelemma}

We prove Lemma~\ref{lem:multiplicity} by strong induction on \(d\).
Assume \(N>0\), and keep exactly \(d\) labels at each vertex.
If \(d<2^{24}\), select one triple at each vertex. These triples
are all distinct by Lemma~\ref{lem:records}, so
\(N\le P^3\le d^5 F(P,d)\le C F(P,d)\).

Suppose now that \(d\ge2^{24}\) and \(N>C F(P,d)\).
Drop empty rows and reduce \(P\) to the number left. The strict
inequality persists by monotonicity. Set
\[
            r=P/d,\qquad Q=\lceil64r\rceil,\qquad B=2^{12}.
\]

\subsection{One cut for many vertices}

While at least \(Q\) rows remain, choose a vertex set of minimum
\(R\)-diameter meeting at least \(Q\) of them at records. Take
\(Q\) such rows as a group, choose an anchor in the set on each,
and remove the group from the available rows. The minima exist
by finiteness, with \(+\infty\) allowed. They are nondecreasing,
since the eligible sets can only decrease. Put any leftover rows
in a last group. There are \(g=\lceil P/Q\rceil\) groups, and
\(64r\le Q\le65r\) gives
\[
                B\le d/65\le g\le d/64+1\le d/32 .
\]

Split this ordered sequence into \(B\) consecutive batches whose
numbers of groups differ by at most one. Each batch has at most
\(2gQ/B\le4P/B\) labels, since \(gQ\le P+Q\le2P\).
For a batch with \(u\) labels, consider the vertices receiving at
least \(d/2\) labels from it. There are none if \(u<\lceil d/2\rceil\).
Otherwise apply induction within this batch. Rounding \(d/2\) up
can only decrease the product, since each factor is nonincreasing
in the degree. Thus~\eqref{eq:ratio} and~\eqref{eq:rescale} bound
the number of such vertices by
\[
 C F(u,\lceil d/2\rceil)
 \le C(u/P)^2 F(P,d/2)
 \le C(4/B)^2\,2^5 F(P,d)<512N/B^2.
\]
Summing over all batches excludes at most \(512N/B=N/8\)
vertices.

At each remaining vertex, stop at the first batch boundary by
which at least \(d/4\) labels have appeared. The last batch added
fewer than \(d/2\) labels, so fewer than \(3d/4\) have appeared.
This is an interior boundary. One boundary therefore works for a
set \(W\) of at least \(N/(2B)\) vertices. Call the rows before
and after it \emph{earlier} and \emph{later}, respectively.
Every vertex of \(W\) has at least \(d/4\) labels of each kind.

Let \(H\) be the minimizing diameter for the last earlier group.
This group was full, since another batch follows. Every earlier
group has anchor diameter at most \(H\). All later rows were
available when the last earlier group was chosen. Consequently
\begin{equation}\label{eq:cut}
 \operatorname{diam}_R X<H\quad\Longrightarrow\quad
       X\text{ meets fewer than }Q\text{ later rows at records}.
\end{equation}
This refers to the table before grouping. The later records will
stay available even as we thin the earlier ones.

\subsection{Keeping triples at all scales}

At each vertex of \(W\), sort the earlier labels by group and
by side of the corresponding anchor. Use the strict prefix and
the weak suffix, so the sides partition the row. In each part
make disjoint triples of labels and leave at most two unused.
There are at most \(2g\) parts per vertex, so at most
\(4g\le d/8\) labels go unused there. The total number \(M\)
of triples satisfies
\begin{equation}\label{eq:supply}
 M\ge |W|\,(d/4-d/8)/3\ge Nd/(48B)>2^{-18}Nd .
\end{equation}
A vertex can carry several triples, but each of its labels occurs
in at most one of them. This disjointness will let us count
vertices even when the number of triples at a vertex varies.

For each pair in a triple, remember the unordered pair of labels
and their common side. There are at most \(PQ\) choices, since
twice the sum of \(\binom{|G'|}{2}\) over the earlier groups
\(G'\) is at most \(PQ\). For a given choice, the vertices
carrying that pair lie on its roundtrip line. When \(H<\infty\),
Lemma~\ref{lem:anchors} puts them in an interval of length at
most \(H\). If \(H=0\), each pair with its side occurs at just
one vertex, since distinct marks on the line have positive
distance. This gives \(M\le PQ\le65dr^2\), contradicting
\eqref{eq:supply} and \(N>C F(P,d)\ge Cr^2\).

Suppose \(0<H<\infty\). For each pair and side place the first
of its vertices in one row's order at zero, and place the others
at their roundtrip distances from it. At level \(j\ge1\), divide
\([0,H]\) into \(2^{j+4}\) equal intervals. Assign a boundary
point to the interval on its right, except that \(H\) belongs to
the last interval. For \(H=\infty\) use a single interval at
every level. In this case any two vertices of the pair are still
at finite roundtrip distance, by the opposite orders.

At a fixed level call the pair, side and interval a \emph{key}.
Each triple belongs to three keys at that level. The assignments
are fixed before any deletion. There are at most
\begin{equation}\label{eq:keys}
                 2^{j+4}PQ\le 2^{11+j}dr^2
\end{equation}
keys at level \(j\). Put
\[
 S=2^{-36}N/r^2,\qquad s_j=S\,2^{-2j},\qquad
 d_0=\lceil d/2^{21}\rceil .
\]
\begin{samepage}
Repeat either of the following operations as long as possible.
\begin{enumerate}
\item If a nonempty key at level \(j\) occurs in fewer than
      \(s_j\) remaining triples, erase all those triples.
\item If a vertex carries fewer than \(d/2^{21}\) remaining
      triples, erase that vertex and all its triples.
\end{enumerate}
\end{samepage}
Only the finitely many levels with \(s_j>1\) can trigger the
first operation. Since the keys stay fixed, a key once emptied
cannot acquire another triple. By~\eqref{eq:keys}, the first
operation thus costs at most
\[
              2^{11}dr^2 S\sum_{j\ge1}2^{-j}=2^{-25}Nd
\]
triples. The second costs at most \(2^{-21}Nd\). Their sum is
less than~\eqref{eq:supply}, so some triples survive. Write
\(V_*\) for the surviving vertices. Deleting earlier triples has
left every later incidence at these vertices intact. Each vertex
therefore has at least \(d_0\) earlier labels in surviving triples
and at least \(d/4\ge d_0\) later labels. In particular \(3\le d_0<d\).

\subsection{\texorpdfstring{T\kern0.04em w}{Tw}o moves that retain a specified label}

A move at level \(j\) selects a pair in the current triple and
passes to any surviving triple with the same key for that pair.
It may stay put. The distance moved is at most \(H/2^{j+4}\)
when \(H\) is finite, and is finite in the other case.

Fix a surviving triple at \(x\) and a label \(a\) in it.
Choose a second label \(b\) in the triple. The key of
\(\{a,b\}\) gives at least \(s_j\) choices for a first move,
at distinct vertices by disjointness. Their third labels \(c\)
are distinct, since three rows meet at most once. From each
resulting triple use the key of \(\{a,c\}\) for a second move.
Again there are at least \(s_j\) choices.

At a final vertex there is a unique surviving triple containing
\(a\). Its two other labels give at most two possibilities for
\(c\), each determining the intermediate triple \(\{a,b,c\}\)
and its vertex. This also accounts for choices in which either
move stays put. Thus two moves reach at least
\begin{equation}\label{eq:moves}
                             s_j^2/2
\end{equation}
distinct vertices carrying the specified \(a\) in a surviving
triple. This remains true when \(s_j<1\).

To see the role of the factor two, let \(s\) be a positive
integer and give each triple on \(s+2\)
labels its own vertex and use just one interval per pair. Every
pair has \(s\) choices. The two moves from \(\{a,b\}\) reach
exactly the \(\binom{s+1}{2}\) triples containing \(a\), since at
least one of their two other labels differs from \(b\). This
example concerns only the count of triples and requires no graph
realization.

\subsection{Counting in nested balls}

Fix \(z\in V_*\). For \(j\ge0\), let \(V_j\) be the vertices in
\(V_*\) at roundtrip distance at most \(H/2^{j+3}\) from \(z\)
if \(H<\infty\). When \(H=\infty\), take those at finite distance
from \(z\) at every level. In either case \(z\in V_j\) and
\(\operatorname{diam}_R V_j<H\). For finite \(H\) this follows
from the triangle inequality, and for infinite \(H\) we also use
the finiteness of \(V_j\).

Write \(x_j=|V_j|\) and let \(a_j\) count the distinct earlier
labels in surviving triples there. By~\eqref{eq:cut} there are
fewer than \(Q\) later labels in the ball. Its center alone carries
at least \(d_0\) of them, so \(Q\ge d_0\).
Apply induction at the smaller degree \(d_0\) twice on this same
ball, first to the earlier incidences in surviving triples and
then to the later incidences. Writing \(U=C F(Q,d_0)\), we obtain
\begin{equation}\label{eq:balls}
       x_j\le\min\{C F(a_j,d_0),U\},\qquad
       a_j\ge Q\sqrt{x_j/U}.
\end{equation}
For the second inequality use~\eqref{eq:ratio} if \(a_j\le Q\)
and \(x_j\le U\) otherwise.

For \(j\ge1\), start from one occurrence in \(V_j\) of each of
the \(a_j\) labels. Two level-\(j\) moves end in \(V_{j-1}\),
since for finite \(H\)
\[
             H/2^{j+3}+2H/2^{j+4}=H/2^{j+2},
\]
and in the infinite case both moves have finite length.
Count incidences of a label with a final vertex. Even when
different labels reach the same vertex, it contributes at most
\(d\) incidences. By~\eqref{eq:moves},
\begin{equation}\label{eq:endpoints}
                       d x_{j-1}\ge a_j s_j^2/2 .
\end{equation}

The sizes of concentric balls need not be comparable at a
prescribed scale. For instance, at the center of a bidirected
unit star the ball of radius one contains only the center, while
the ball of radius two contains the entire star. We can choose a
scale after the deletions because~\eqref{eq:endpoints} holds
simultaneously at every level. Set \(y_j=x_j/U\) and
\(T=S^2Q/(2dU)\). Equations~\eqref{eq:balls} and~\eqref{eq:endpoints}
give
\begin{equation}\label{eq:iteration}
  1/U\le y_j\le1,\qquad
  y_{j-1}\ge T\,2^{-4j}\sqrt{y_j}\quad(j\ge1).
\end{equation}
Choose \(k\ge0\) minimizing \(2^{8k}y_k\). The minimum is
attained since \(y_k\ge1/U\). Comparing with \(k+1\) and with
zero gives \(y_{k+1}\ge2^{-8}y_k\) and
\(2^{8k}y_k\le y_0\le1\). Hence~\eqref{eq:iteration} at \(k+1\)
implies
\[
            T\le 2^{4(k+1)+4}\sqrt{y_k}\le 2^8 .
\]

\emph{Closing the induction.}
Substituting for \(S\) and \(U\) now gives
\[
             N^2\le 2^{81}r^4(d/Q)\,C F(Q,d_0).
\]
Since \(Q\le2^7r\) and \(d_0\ge d/2^{21}\), monotonicity and
\eqref{eq:rescale} yield
\(F(Q,d_0)\le 2^{7\cdot3+21\cdot5}F(r,d)=2^{126}F(r,d)\).
Also
\[
             \frac dQ\le\frac{2^{21}}{\max\{1,r/d\}},
\]
using \(Q\ge r\) for \(r\ge d\) and \(Q\ge d_0\) for \(r<d\).
The powers of two contribute a total exponent of \(81+126+21=228<256\).
Applying the shift identity~\eqref{eq:shift}, we conclude that
\[
 N^2\le 2^{228} C F(P,d)^2<C^2 F(P,d)^2.
\]
This contradicts \(N>C F(P,d)\) and proves
Lemma~\ref{lem:multiplicity}.\hfill\(\square\)

\subsection{\texorpdfstring{F\kern0.04em r}{Fr}om multiplicities to arcs}

\begin{proof}[Proof of Theorem~\ref{thm:multiscale}]
For \(p=0\) there is nothing to prove. Let \(1\le p\le n^2\).
For \(1<h\le p\) the untruncated factors \(p/h^i\) decrease
through one. Thus the largest partial product of their weighted
powers is the product of the factors at least one. This gives
\begin{equation}\label{eq:max}
                   F(p,h)=\max_{j\ge1}p^{A_j}h^{-B_j}.
\end{equation}
Here and in evaluating \(D\), we may take \(p\ge1\) real.
The row counts and multiplicity thresholds in the table lemma
are still integers.
Since \(2\le A_j\le B_j\), we have \(1\le D\le p\).

\emph{The general bound.}
Let \(N_h\) count the vertices with at least \(h\) labels in
the original table. For integers \(3\le h\le p\) with \(h>D\),
Lemma~\ref{lem:multiplicity} and~\eqref{eq:max} imply
\[
       N_h\le C F(p,h)
       \le Cn\max_{j\ge1}(D/h)^{B_j}\le Cn(D/h)^2,
\]
since \(p^{A_j}\le nD^{B_j}\). Put
\(J=\lceil 2^{128}D\rceil\). A vertex with \(q\) labels counts
once in each of \(N_1,\ldots,N_q\). We bound \(N_h\le n\) up to \(J\)
and use \(1/h^2\le 1/(h-1)-1/h\) beyond \(J\), obtaining
\[
 m=\sum_{h=1}^p N_h
   \le nJ+CnD^2/J
   \le (2^{129}+1)nD\le 2^{130}nD .
\]
This proves~\eqref{eq:general}, including \(p=1,2\) and all
cases where the tail is empty.

\emph{Square-root demand.}
For \(n>1\) evaluate~\eqref{eq:max} at
\(p_0=\sqrt n\) and \(h=n^{7/68}\). Precisely the first four
bases exceed one because \(4\cdot7<34<5\cdot7\). Hence
\[
   F(p_0,h)=p_0^{23/8}h^{-17/4}=n,\qquad
   \frac{A_4}{2}-\frac7{68}B_4=\frac{23}{16}
                      -\frac7{68}\cdot\frac{17}4=1 .
\]
Every term in the supremum defining \(D\) at \(p_0\) is at
most \(h\), with equality at \(j=4\). For \(p\le Kp_0\) each
term is therefore at most \(K^{A_j/B_j}h\le Kh\).
Thus \(D\le K n^{7/68}\), proving~\eqref{eq:square}. For
\(n=1\) all demands are diagonal and \(m=0\).

\emph{A simpler estimate.}
The total weight after the second factor is \(1/2\). Replacing
all bases from the third onwards by the third one gives, for
\(1<h\le p\),
\begin{align*}
 F(p,h)
 &\le (p/h)^2\max\{1,p/h^2\}^{1/2}
              \max\{1,p/h^3\}^{1/2}\\
 &=\max\{p^2/h^2,\ p^{5/2}/h^3,\ p^3/h^{9/2}\}.
\end{align*}
The equality follows by splitting at \(p=h^2\) and \(p=h^3\).
Set
\[
       D_*=\max\{1,\ p/\sqrt n,\ p^{5/6}/n^{1/3},\
                                     p^{2/3}/n^{2/9}\}.
\]
Each of the three terms in the maximum for \(F\) is at most
\(n(D_*/h)^2\) when \(h>D_*\). The same tail sum thus gives
\(m\le2^{130}nD_*\). For \(p\le n\), the term \(p\sqrt n\)
is at most \(n^{2/3}p^{5/6}\). This proves~\eqref{eq:short}.
\end{proof}

\section{Choosing the distribution on paths}\label{sec:selection}

We turn to~\eqref{eq:dense}, independently of the diameter estimates.
Assume \(\sqrt n\le p\le n^2\), and put
\begin{equation}\label{eq:constants}
 \delta=2^{-65530},\qquad
 \lambda=\delta/32=2^{-65535}=2\gamma,\qquad s=2^{-24000}.
\end{equation}
Our target is \(m\le8p\Delta^{1-\lambda}\), since \(p\Delta=n\sqrt p\).
If \(\Delta<2^{200000}\), then \(\Delta^\lambda<2\) and
\eqref{eq:elementary} suffices. Suppose henceforth that
\begin{equation}\label{eq:contradiction}
               \Delta\ge2^{200000},\qquad m>8p\Delta^{1-\lambda}.
\end{equation}

We will use three successive windows on each path. In a window the
walk can switch paths at shared records. If every starting path can
send mass to every ending path with probability greater than two
thirds of its stationary probability, a simple formula will couple
the three windows to return each walk to its own path. To achieve
this, we need a distribution for which all three window centers
are stable under bounded changes of density. We first control the
whole lists, then select this distribution using entropy.

\subsection{A restriction of the vertex set}

Discard lists longer than \(\Delta^{9/8}\). By~\eqref{eq:count} they
cost at most \(4n^2/\Delta^{9/8}=4p\Delta^{7/8}\) records.
Discard also the singletons, at cost at most \(p\).
At least \(3p\Delta^{1-\lambda}\) records remain.
For the remaining lists maximize, over nonempty vertex sets \(U\),
\[
      \Phi(U)=\frac{\sum_{i:\,r_i(U)\ge2}r_i(U)^2}{|U|^{2-\delta}} .
\]
Fix a maximizer and write \(u=|U|\), \(r_i=r_i(U)\).
By~\eqref{eq:count} at \(U\) and Cauchy--Schwarz at \(V\),
\[
        4u^\delta\ge \Phi(U)\ge \Phi(V)\ge 9n^\delta \Delta^{-2\lambda}.
\]
Thus \(u\ge n \Delta^{-1/16}\), since~\eqref{eq:constants} gives
\(2\lambda/\delta=1/16\).

Retain the indices \(I=\{i:r_i\ge R_0\}\), where \(R_0=\Delta^{1/2}\).
The discarded fraction of the numerator of \(\Phi(U)\) is at most
\[
 \frac{p\Delta}{u^{2-\delta}\Phi(U)}
       \le \frac19\Delta^{-1+1/8+2\lambda}\le \Delta^{-3/4}.
\]
Set \(Z=\sum_{i\in I}r_i^2\) and \(q_i=r_i^2/Z\).
Since \(\Phi(U)u^{2-\delta}\ge9u^2\Delta^{-2\lambda}\), we have
\begin{equation}\label{eq:atoms}
 Z\ge u^2\Delta^{-2\lambda},\qquad
 \max_{i\in I}q_i\le\frac{\Delta^{3/8+2\lambda}}p
                         \le \Delta^{-1/4}<s .
\end{equation}
Here \(r_i^2\le \Delta^{9/4}\), \(n^2=p\Delta^2\), and \(p\ge\sqrt n\)
gives \(p\ge \Delta^{2/3}\). From now on we use only the \(r_i\)
records of list \(i\) in \(U\), keeping the original paths.

\begin{lemma}[Two bounds for a set of contacts]\label{lem:restriction}
For \(B\subseteq U\) let \(\beta=|B|/u\) and
\(f_i(B)=r_i(B)/r_i\). If \(w\) is a nonnegative measure of mass
at most one on \(I\), with \(w_i\le Tq_i\) for \(T\ge1\), then
\begin{align}
 \sum_i w_i f_i(B)&\le \beta+\sqrt{5\delta T}, \label{eq:variance}\\
 \sum_i w_i f_i(B)&\le \sqrt{2T}\,\beta^{1-\delta/2}+1/R_0 .
                                                   \label{eq:smallset}
\end{align}
\end{lemma}

\begin{proof}
For \(B\ne\varnothing\), maximality and
\((1-\Delta^{-3/4})^{-1}\le1+\delta\) give
\[
  \sum_{i\in I:\,r_i(B)\ge2}q_i f_i(B)^2
  \le\frac{\Phi(U)|B|^{2-\delta}}{Z}
  \le(1+\delta)\beta^{2-\delta}.
\]
This also holds for the empty set. The remaining indices contribute
at most \(1/R_0^2\) to the full second moment. For \(0\le x\le1\)
we have \(x^{2-\delta}\le x^2+\delta\), by differentiating
\(x^a\) in \(a\ge1\). Thus \(\E_q f_i(B)^2\le\beta^2+5\delta\)
since \(1/R_0^2\le\delta\). Apply this also to the complement and use
\[
 (f-\beta)^2=(1-\beta)f^2+\beta(1-f)^2-\beta(1-\beta)
\]
to get \(\E_q(f_i(B)-\beta)^2\le5\delta\).
Cauchy--Schwarz with \(\sum_i w_i^2/q_i\le T\) proves
\eqref{eq:variance}. For~\eqref{eq:smallset} apply Cauchy--Schwarz
only on the indices with \(r_i(B)\ge2\). On the rest,
\(f_i(B)\le1/R_0\). Since the total mass is at most one, separating
the singletons in this way keeps the error independent of \(T\).
\end{proof}

\subsection{Local times and center distributions}\label{sec:times}

Place record \(j\) of restricted list \(i\) at time
\((j-1/2)/r_i\). All intervals are half-open, closed on the left.
An interval of width \(b\) contains between \(br_i-1\) and \(br_i+1\)
records. Times index records locally on each path and need not agree
at a shared vertex. The successive widths in \([0,1)\) are
\[
 \begin{array}{c|cccc}
  &\text{window 1}&\text{unchanged gap}&\text{window 2}&\text{window 3}\\
  \hline
  \text{width}&7/24&1/8&7/24&7/24
 \end{array}
\]
Each window has a left side of width \(1/48\), a center of width
\(1/4\), and a right side of width \(1/48\). The gap forces some
rerouted walks to use an arc owned by a different path.

Let \(C_i^t\) be the uniform law on the records of \(i\) in center
\(t\in\{1,2,3\}\). Write \(C_w^t=\sum_i w_i C_i^t\) for a mixture.
Since \(r_i/4-1\ge2r_i/9\),
\begin{equation}\label{eq:center}
                       C_i^t(B)\le(9/2)f_i(B).
\end{equation}
For probability laws \(X,Y\), let
\(\TV(X,Y)=\max_B|X(B)-Y(B)|=\frac12\sum_v|X(v)-Y(v)|\).
All inequalities between measures are coordinatewise.

\subsection{Simultaneous selection by truncated relative entropy}

An exceptional reweighting in one center should force an increase
in an entropy functional. Ordinary relative entropy can be as large
as \(\ln u\), which would make the retained mass depend on \(u\).
We continue \(x\ln x\) linearly past a fixed threshold. The price
is a loss of curvature in the tail, controlled by~\eqref{eq:variance}.

\begin{lemma}\label{lem:selection}
There is a measure \(0\le h\le q\) of mass \(|h|\ge4s\) such that
\(\nu=h/|h|\) satisfies
\begin{equation}\label{eq:stable}
     \TV(C_w^t,C_\nu^t)\le 7/80
     \quad(t=1,2,3)
\end{equation}
for every probability law \(w\le2^{40}\nu\) on \(I\).
\end{lemma}

\begin{proof}
Use natural logarithms and write \(\int\) for integration against
the uniform law on \(U\). With \(0\ln0=0\), put
\[
 \phi(x)=
 \begin{cases}
  x\ln x & 0\le x\le5,\\
  (1+\ln5)x-5 & x>5,
 \end{cases}
 \qquad
 \mathcal E(w)=\sum_{t=1}^3\int\phi(u C_w^t).
\]
For a probability law \(w\), the function \(v\mapsto u C_w^t(v)\)
has integral one. Jensen's inequality and the linear upper bound
on \(\phi\) give \(0\le\mathcal E(w)\le3(1+\ln5)<8\).
Choose \(h\) maximizing
\begin{equation}\label{eq:objective}
                 \mathcal E(h/|h|)+\frac{\ln |h|}{2000}
 \quad\text{over }0\le h\le q,\quad |h|>0 .
\end{equation}
The objective tends uniformly to \(-\infty\) as the mass tends
to zero, so a maximum exists by compactness away from zero.
Comparison with \(q\) yields \(|h|\ge e^{-16000}>4s\).
Here and below it suffices to use \(0.69<\ln2<0.70\) and
\(\ln5<5/3\). Set \(\nu=h/|h|\).

\emph{The clipped tail.}
Let \(\clip(x)=\min\{x,5\}\). For every probability law
\(w\le(2^{40}/s)q\), every center density \(x=u C_w^t\) satisfies
\begin{equation}\label{eq:tail}
       \int (x-\clip(x))
       \le \tfrac92\sqrt{5\delta\,2^{40}/s}\le2^{-11}.
\end{equation}
Indeed on \(B=\{x>5\}\) the left side is \(C_w^t(B)-5\beta\).
Apply~\eqref{eq:center} and~\eqref{eq:variance} and use
\((9/2)\beta\le5\beta\).

\emph{Curvature after clipping.}
For probability densities \(x,y\) with \(x\) supported on the
support of \(y\), we claim
\begin{equation}\label{eq:curvature}
 \int\bigl(\phi(x)-\phi(y)-\phi'(y)(x-y)\bigr)
 \ \ge\ \frac12\left(\int|\clip(x)-\clip(y)|\right)^2 .
\end{equation}
Use zero at common zeros. Pointwise, replacing both inputs on the
left by their clipped values can only decrease the integrand.
For \(y\ge5\) the supporting line at \(y\) is the line at \(5\).
For \(y<5<x\) the integrand is increasing in \(x\).
Put \(X=\clip(x)\), \(Y=\clip(y)\), \(z_r=(1-r)Y+rX\).
Equal clipped endpoints contribute zero. For unequal endpoints
the open segment lies strictly between zero and five, where the
second derivative at \(z_r\) is \(1/z_r\).
For \(0<r<1\), Cauchy--Schwarz and \(\int z_r\le1\) give
\[
       \int\frac{(X-Y)^2}{z_r}\ge\left(\int|X-Y|\right)^2.
\]
Integrate in \(r\) with weight \(1-r\) from zero to one.
Taylor's formula with integral remainder gives~\eqref{eq:curvature},
by a limit at a zero endpoint.

\emph{Splitting the maximizing measure.}
Suppose \(w\le2^{40}\nu\) violates~\eqref{eq:stable} in some center.
Write \(a=2^{-40}\) and \(\nu=aw+(1-a)w'\) for a probability law
\(w'\). Both \(|h|aw\) and \(|h|(1-a)w'\) are feasible in
\eqref{eq:objective}. The densities of \(w\) and \(\nu\) in that
center differ in \(L^1\) by more than \(7/40\). Both laws satisfy
the hypothesis of~\eqref{eq:tail}, so the clipped distance exceeds
\(7/40-2^{-10}\). Apply~\eqref{eq:curvature} to each child relative
to the parent. In the weighted average the linear terms cancel,
and the other centers contribute nonnegative differences. Hence
\[
   a\mathcal E(w)+(1-a)\mathcal E(w')-\mathcal E(\nu)
        \ge \tfrac a2(7/40-2^{-10})^2>3a/200 .
\]
The corresponding loss from the logarithmic term is
\[
     \frac{-a\ln a-(1-a)\ln(1-a)}{2000}
     \le\frac{a(1+40\ln2)}{2000}<3a/200 .
\]
One child would improve~\eqref{eq:objective}. Allowing fractions
of atoms in \(h\) is what makes this split feasible for every
bounded reweighting.
\end{proof}

\section{Switching at shared records}\label{sec:switches}

\subsection{A schedule and a common set of paths}

Fix \(\nu\) from Lemma~\ref{lem:selection}. On each of the six
sides of the windows put consecutive intervals in the order given
below, proceeding from the outside towards the center. Set
\(J=\lceil(\log_2 \Delta)/32\rceil\). In addition to the width \(b\),
the table specifies a tolerance \(e\) and a load parameter \(c\).
\begingroup
\renewcommand{\arraystretch}{1.25}
\begin{equation}\label{eq:schedule}
\begin{array}{lccc}
 \text{intervals on one side}&b&e&c\\ \hline
 \text{two initial intervals}&2^{-7}&2^{-11}&2^{-16}\\
 \text{one for each }j=J,\ldots,1&2^{-8-j}&2^{-10-j}&2^{-14-2j}
\end{array}
\end{equation}
\endgroup
Their total width is at most \(5/256<1/48\). Leave the unused
space on the outside. Even the smallest width has \(bR_0\ge2\)
since \(J\le1+(\log_2 \Delta)/32\) and \(\log_2 \Delta\ge200000\).
For a given interval let \(P_i\) be the uniform law on its record
vertices on list \(i\), called its contact law. Then
\begin{equation}\label{eq:contact}
             P_i(B)\le(2/b) f_i(B),\qquad P_i(v)\le2/(br_i).
\end{equation}

Start with the support of \(\nu\). For each interval
in~\eqref{eq:schedule}, a vertex is
\emph{light} if its load \(\sum_i\nu_iP_i(v)\) over the remaining
indices is less than \(c/u\). Whenever some index puts more than
\(e\) of its contact law on light vertices in some interval, delete
it and charge that interval. The weights stay fixed throughout the
deletions. More precisely, charge \(\nu_iP_i(v)\) at each light
vertex of the offending interval when deleting \(i\).
For each interval and vertex, all charges from the time it first
becomes light sum to at most \(c/u\), since the loads only decrease.
Hence the mass of indices deleted on account of one interval is at
most \(c/e\). The sum of these bounds over all six sides is
\[
       6\left(2\cdot2^{-5}+\sum_{j\ge1}2^{-4-j}\right)=3/4 .
\]

Let \(H\) be the surviving indices, and let \(\mu\) be \(\nu\)
conditioned on \(H\), extended by zero on \(I\setminus H\). Then
\begin{equation}\label{eq:survive}
        \mu\le4\nu\le q/s,\qquad |H|\ge2,
\end{equation}
by \(|h|\ge4s\) and the strict atom bound~\eqref{eq:atoms}.
In each side interval put \(P=\sum_{i\in H}\mu_iP_i\).
Normalization only increases the loads on the remaining support,
so for each \(i\in H\)
\begin{equation}\label{eq:light}
                     P_i\{v:P(v)<c/u\}\le e .
\end{equation}

\subsection{One switch and its arc loads}

All switch matrices act on the surviving labels in \(H\).
Use one switch per scheduled interval and one per center, with
\(P_i=C_i^t\) in center \(t\). Given the current label \(i\), choose a
contact \(v\) with law \(P_i\), then choose the new label \(k\)
with probability \(\mu_k P_k(v)/P(v)\), where \(P\) is the mixture
for this interval. Each surviving label has positive mass, so
a contact sampled from that label has positive mixture mass.
The transition matrix is
\begin{equation}\label{eq:switch}
 K(i,k)=\sum_{v:\,P(v)>0} P_i(v)\frac{\mu_kP_k(v)}{P(v)} .
\end{equation}
Its rows sum to one, and \(\mu_iK(i,k)=\mu_kK(k,i)\).
In particular \(\mu\) is stationary. On unused intervals and the
gap the path label stays fixed.

To interpret the switches as directed walks, cut each path at every
time boundary immediately after the entering arc of its last
restricted record strictly before the boundary. If there is no such
record use the path's initial vertex. Append the suffix from the cut
at time one to the destination. In a switching interval follow path
\(i\) from its initial cut to \(v\), then path \(k\) from \(v\)
to its final cut. On both paths the contact is after the initial
cut and no later than the final cut. Successive pieces thus join
even when the contact has different local times on the two lists.

\begin{lemma}\label{lem:loads}
With input law \(\mu\), the expected number of traversals of each
arc during a switch equals its load from traversing the original
pieces with masses \(\mu_i\).
\end{lemma}

\begin{proof}
The mass arriving at contact \(v\) on \(i\) is \(\mu_iP_i(v)\).
The mass leaving \(v\) on \(i\), summed over incoming labels, is
\(P(v)\mu_iP_i(v)/P(v)=\mu_iP_i(v)\) whenever \(P(v)>0\).
For each \(v\) with \(P_i(v)>0\), the prefix through \(v\) and
suffix from \(v\) partition the original piece of \(i\). Summing
over these contacts gives mass \(\mu_i\) on each arc occurrence of
that piece. Summing over labels counts shared arcs with their full
multiplicities.
\end{proof}

\section{\texorpdfstring{F\kern0.04em r}{Fr}om a single label to a whole window}\label{sec:mix}

Starting at a particular label can give a very high density relative
to \(\mu\). Two contacts control this density in terms of \(\Delta\)
alone. The shorter intervals then lower the bound by a fixed factor
at each step. We estimate a part of the probability law from below,
keeping the full stochastic process for Lemma~\ref{lem:loads}.

\begin{lemma}\label{lem:side}
Traverse either side of a window from its outside to its center,
using reverse time on the right. From any one starting label in \(H\) the
resulting law \(f\) dominates a subprobability \(f_0\) satisfying
\[
             |f_0|\ge1-3/1024,\qquad f_0\le2^{38}\mu .
\]
\end{lemma}

\begin{proof}
Each switch is reversible, so on the right the individual matrices
are used in reverse chronological order. To obtain a lower bound,
we discard transitions through light vertices at every step.
These discards affect only the estimate. The walks still use the
full transition matrices. By~\eqref{eq:light} the loss is at most
\(e\) per interval for any input of mass at most one. Nonnegativity
of the kernels preserves domination at subsequent steps.

\emph{The first two contacts.}
Write \(P_i,Q_i\) for their contact laws, \(P,Q\) for the respective
mixtures, and \(c=2^{-16}\). Expanding~\eqref{eq:switch} twice,
the retained mass at \(k\) starting from \(i\), divided by \(\mu_k\),
is at most
\begin{align}
 \left(\frac uc\right)^2\sum_{v,w}P_i(v)Q_k(w)
             \sum_{\ell\in H}\mu_\ell P_\ell(v)Q_\ell(w)
 &\le \frac{2^{48}u^2}{s Z}
 \le \frac{2^{48}\Delta^{2\lambda}}s .
 \label{eq:two}
\end{align}
Indeed the retained terms have \(P(v),Q(w)\ge c/u\).
For given \(v,w\), a contributing intermediate list \(\ell\)
contains \(v,w\) in that order in the direction of traversal.
The intervals are disjoint, so \(v\ne w\). In reverse time all
candidate lists have the opposite original order. In either case
Lemma~\ref{lem:records} permits at most one such \(\ell\).
By~\eqref{eq:contact} and~\eqref{eq:survive} its contribution is
at most
\[
          \frac{r_\ell^2}{sZ}\left(\frac{2^8}{r_\ell}\right)^2
          =\frac{2^{16}}{sZ}.
\]
Now use \(\sum_{v,w}P_i(v)Q_k(w)=1\) and~\eqref{eq:atoms}.

\emph{Reducing the density.}
Set \(M_j=2^{38+32j}\) for \(0\le j\le J\).
The last bound of~\eqref{eq:two} is at most \(M_J\), since
\(32J\ge\log_2 \Delta\) and \((1-2\lambda)\log_2 \Delta\ge24010\).
At interval \(j\), suppose the incoming subprobability satisfies
\(w\le M_j\mu\). Let \(X=\sum_i w_iP_i\) and \(P=\sum_i\mu_iP_i\).
Besides light vertices discard the contacts in
\[
        B=\{v:P(v)\ge c/u,\ X(v)>M_{j-1}P(v)\},
              \qquad c=2^{-14-2j}.
\]
By \(|X|\le1\), their fraction satisfies
\begin{equation}\label{eq:beta}
         \beta=|B|/u\le (cM_{j-1})^{-1}=2^{8-30j}.
\end{equation}
On all remaining vertices \(X(v)\le M_{j-1}P(v)\).
Multiplying by \(\mu_kP_k(v)/P(v)\) and summing shows that
the outgoing mass at \(k\) is at most \(M_{j-1}\mu_k\).

\emph{Cost of the additional discard.}
By~\eqref{eq:contact}, \(X(B)\) is at most \(2^{9+j}\) times
either right side of Lemma~\ref{lem:restriction}, with
\(T=M_j/s\) by~\eqref{eq:survive}. We bound each of the two terms
in the chosen estimate by \(2^{-20-2j}\).

If \(1\le j\le1100\), use~\eqref{eq:variance}.
By~\eqref{eq:beta}, \(\beta\le2^{-20-2j}\), and
\[
          \sqrt{5\delta T}\le2^{-20744+16j}\le2^{-20-2j}.
\]
If \(j>1100\), use~\eqref{eq:smallset}. Since
\(1-\delta/2\ge31/32\), we have
\[
 \sqrt{2T}\,\beta^{1-\delta/2}
  \le 2^{12020+16j+(31/32)(8-30j)}\le2^{-20-2j}.
\]
The last exponent comparison holds at \(1101\) and improves as
\(j\) increases. Also \(R_0^{-1}\le2^{-20-2j}\) because
\(j\le1+(\log_2\Delta)/32\).

In either case \(X(B)\le2^{-10-j}=e\).
Descending induction now gives the cap \(M_0\). The two initial
intervals lose mass only at light vertices. The total loss is at most
\[
                2\cdot2^{-11}+2\sum_{j\ge1}2^{-10-j}=3/1024 .
\]
\end{proof}

\begin{lemma}\label{lem:window}
For \(t=1,2,3\) let \(W_t\) be the product of the full switch
matrices of window \(t\) in chronological order, acting on row laws.
For every \(i,k\in H\),
\begin{equation}\label{eq:window}
                         W_t(i,k)>\tfrac23\mu_k .
\end{equation}
\end{lemma}

\begin{proof}
Write \(W_t=A K B\), with \(K\) the center switch.
Run the left side forward from \(i\) and the right side backward
from \(k\). The resulting probability laws are
\[
             f_\ell=A(i,\ell),\qquad
             g_\ell=\mu_\ell B(\ell,k)/\mu_k .
\]
The second identity follows by reversing the order of the factors
in \(B\) and using detailed balance for each switch. The product
itself need not be reversible.
Lemma~\ref{lem:side} gives \(f_0\le f\) of mass at least
\(1-3/1024\) and \(f_0\le2^{38}\mu\le2^{40}\nu\).
Normalizing \(f_0\) could violate this last cap on a tight coordinate.
Instead, extending \(f_0\) by zero from \(H\) to \(I\), fill the
unused capacity by taking
\[
   f'=f_0+\frac{1-|f_0|}{2^{40}-|f_0|}\,(2^{40}\nu-f_0).
\]
Then \(f'\) is a probability law on \(I\) with \(f'\le2^{40}\nu\).
It shares \(f_0\) with \(f\), so \(\TV(f,f')\le3/1024\).
The same construction applies to \(g\). These completed laws on
\(I\) serve only for comparison in Lemma~\ref{lem:selection}.

The actual center contact laws \(X=C_f^t\) and \(Y=C_g^t\) are
each within \(7/80+3/1024\) of \(C_\nu^t\) in total variation,
by Lemma~\ref{lem:selection} and contraction under the contact map.
Indeed, mixing the \(C_i^t\) cannot increase the sum of absolute
differences of two laws. Let \(P=C_\mu^t\). Both \(X\) and \(Y\)
vanish off its support. Expanding~\eqref{eq:switch} at the center,
then applying Cauchy--Schwarz with weights \(P(v)\), gives
\begin{align*}
 \frac{W_t(i,k)}{\mu_k}
 &=\sum_{v:\,P(v)>0}\frac{X(v)Y(v)}{P(v)}
   \ \ge\ \left(\sum_v\sqrt{X(v)Y(v)}\right)^2\\
 &\ge \bigl(1-\TV(X,Y)\bigr)^2
 \ \ge\ \bigl(1-2(7/80+3/1024)\bigr)^2
 =\frac{4397409}{6553600}>\frac23 .
\end{align*}
The second inequality uses \(\sqrt{xy}\ge\min\{x,y\}\).
\end{proof}

\section{A cyclic coupling of three windows}\label{sec:rerouting}

The three window products are stochastic with common stationary
law \(\mu\). Using fresh randomness in each window need not
return a walk to its starting label. We instead prescribe all three
boundary labels at once, keeping the required joint law of the two
labels of each window.

\begin{lemma}\label{lem:cycle}
There is a strictly positive law on \(H^3\) whose successive cyclic
pairs \((i,j),(j,k),(k,i)\) have masses
\(\mu_iW_1(i,j),\mu_jW_2(j,k),\mu_kW_3(k,i)\), respectively.
\end{lemma}

\begin{proof}
Start with the product law and add the three deviations of the
desired pair densities from one. This gives the mass
\begin{equation}\label{eq:cycle}
 \mu_i\mu_j\mu_k
 \left(\frac{W_1(i,j)}{\mu_j}+\frac{W_2(j,k)}{\mu_k}
                  +\frac{W_3(k,i)}{\mu_i}-2\right).
\end{equation}
By~\eqref{eq:window} each ratio exceeds \(2/3\), so the mass is
positive. Summing in \(k\), the second
ratio averages to one by stochasticity and the third by stationarity.
This leaves \(\mu_i W_1(i,j)\). The two other identities follow
by cycling the indices, and the first gives total mass one.
\end{proof}

\begin{proof}[Proof of \eqref{eq:dense}]
Draw a triple from~\eqref{eq:cycle}. In the three windows run the
original switches conditional on the respective transitions
\(i\to j\), \(j\to k\) and \(k\to i\).
All these conditioning events have positive probability.
Follow \(j\) in the unchanged gap after window one, and follow \(i\)
on the initial and final pieces. The cuts of Section~\ref{sec:switches}
make this a walk between the endpoints of demand \(i\). Its initial
label has law \(\mu\).

In each window, average the conditional law of the switches over
that window's pair of boundary labels. Lemma~\ref{lem:cycle}
gives this pair exactly its original joint law with input \(\mu\),
so averaging restores the joint law of all internal contacts as
well. By stationarity each individual switch therefore receives \(\mu\).
The gap and the end pieces also have label law \(\mu\).
Lemma~\ref{lem:loads} shows that the expected arc loads of the
resulting walks are exactly those of the original paths with masses
\(\mu_i\).

Take the earliest \(i\in H\) in the ownership order and any
\(j\in H\setminus\{i\}\), possible by~\eqref{eq:survive}.
The gap of \(j\) contains at least \(r_j/8-1>0\) restricted records.
The entering arc of any such record belongs to \(j\), so it cannot
lie on the earlier path \(\pi_i\). The gap traverses that arc.
Since~\eqref{eq:cycle} is positive, a positive mass of walks for
demand \(i\) thus differs from \(\pi_i\).

Every walk has perturbed length at least the shortest length for
its own endpoints. By uniqueness this inequality is strict on the
positive mass just found. But expected length is the scalar product
of the perturbed lengths with the expected arc loads, which did
not change. This contradiction rules out~\eqref{eq:contradiction}
and completes the proof of Theorem~\ref{thm:full}.
\end{proof}

\section{Extensions and lower bounds}\label{sec:extensions}

\subsection{Arc lengths of either sign}

\begin{corollary}\label{cor:real}
For arbitrary real arc lengths, with distance defined as the
infimum of walk lengths in the extended reals, both parts of
Theorem~\ref{thm:full} hold up to absolute constant factors.
If there is no negative cycle, the stated constants suffice.
\end{corollary}

\begin{proof}
In a graph without negative cycles add a temporary source joined
to every vertex by a zero-length arc. Its finite distances \(a(v)\)
give nonnegative lengths \(w(x,y)+a(x)-a(y)\) on the original
arcs. The change in length telescopes on every walk, hence preserves
all comparisons and the preserver property in every subgraph.
Remove the source before applying Theorem~\ref{thm:full}.

For the general case work inside a minimal preserver. Call a
strongly connected component bad if it contains a negative cycle.
In each bad component choose one simple negative cycle and a vertex
\(z\) on it. These disjoint cycles cost at most \(n\) arcs in
total. A pair has distance \(-\infty\) exactly when it can reach
and leave such a component on a walk from its source to its target.
Indeed a negative cycle can be repeated, and in the absence of
such a cycle all cycles on relevant walks can be removed without
increasing their length.

For each demand \((x,y)\) of distance \(-\infty\), choose one such
component and its \(z\). Give the arcs of this preserver unit length
and, inside it, choose a minimal preserver separately for each of the
two auxiliary demand sets \((x,z)\) and \((z,y)\), applying the
theorem to each. Restore the
original lengths. Between the two retained walks we can repeat the
retained cycle through \(z\) to obtain arbitrarily negative lengths.
For finite demands no walk between the endpoints visits a bad
component. Isolate all bad components' vertices by removing their
incident arcs, and apply the first paragraph to the remaining
graph on the same \(n\) vertices. Each application uses at most
\(p\) pairs, which can be padded to \(p\) if needed. Unreachable
pairs stay unreachable. The union lies inside the original minimal
preserver and preserves every demand, so minimality forces equality.
The extra \(n\) arcs are absorbed in both bounds, since
\(\Delta^{2\gamma}\le\sqrt p\) for
\(p\ge\sqrt n\).
\end{proof}

\subsection{Undirected edges and roundtrips}

For an inclusion-minimal undirected preserver with nonnegative
lengths, replace each edge by two opposite arcs and orient each
demand once. Take a minimal directed preserver and project its
arcs back to edges. The projection retains a shortest path for
each reachable pair, hence by minimality contains every original
edge. Thus the same bounds hold for the undirected edge count.

\begin{corollary}\label{cor:roundtrip}
For any \(p\) unordered pairs in a nonnegatively weighted digraph,
one can preserve all the roundtrip distances
\(d_G(x,y)+d_G(y,x)\) using at most twice the applicable bounds in
Theorem~\ref{thm:full}.
\end{corollary}

\begin{proof}
Preserve the two orientations in separate applications and take the
union. Every summand is preserved, including infinite distances.
\end{proof}

For \(\sqrt n\le p\le n^{3/2}\), we have \(\Delta\ge n^{1/4}\), so
\eqref{eq:dense} gives \(8n^{1-\gamma/2}\sqrt p\) arcs.
In particular, with \(\varepsilon=\gamma/4\) and sufficiently
large \(n\), the directed and roundtrip bounds in this range are
at most \(3n^{1-\varepsilon}\sqrt p\) and
\(6n^{1-\varepsilon}\sqrt p\), respectively.

\subsection{A benchmark for weighted digraphs}

For a nonempty demand set, the classical worst-case lower bound
is \(\Omega(n+(np)^{2/3})\). We give a directed variant of the
weighted undirected grid construction of Coppersmith and
Elkin~\cite{ce06}. Bodwin~\cite[Table~1]{bodwin} records their bound.
For \(\sqrt n\le p\le n^2\), Hoppenworth, Xu and Xu
\cite[Theorem~6.1]{hxx} obtain the nonlinear term for weighted
digraphs even under approximate preservation.

A single path with its endpoint demand forces \(n-1\) arcs.
Let \(n\ge4\), \(q=\lfloor\sqrt n\rfloor\). For \(p<2q\) the
path suffices. Otherwise take a \(q\times q\) grid and isolated
vertices, and set
\[
 r=\min\{\lfloor q/2\rfloor,\lfloor(p/(2q))^{1/3}\rfloor\}
     =\Theta((p/q)^{1/3}).
\]
For each coprime pair \(1\le a,b\le r\), include all steps
\((a,b)\) within the grid with their Euclidean lengths. At least
\(r^2/4\) directions qualify, since the number of excluded pairs
is at most \(r^2\sum_{d\ge2}d^{-2}<3r^2/4\).
In each direction demand the endpoints of every maximal nontrivial
chain of steps. Its start lies in the first \(a\) columns or first
\(b\) rows, giving at most \(2qr^3\le p\) demands in total.

Equality in the triangle inequality forces a shortest path to
use only that direction, and coprimality leaves only one step of
that slope. Each direction contributes
\((q-a)(q-b)\ge q^2/4\) forced arcs. Together they give
\(\Omega(q^2r^2)=\Omega((np)^{2/3})\) arcs. Pad either demand
set to size \(p\) with arbitrary unused ordered pairs. This leaves
all forced arcs in place. In particular, at \(p=n\) the lower
exponent is \(4/3\) and the upper exponent is \(3/2-\gamma\).

\section{Applications under a single failure}\label{sec:fault}

\subsection{One pair of vertices}

For one failed arc, Bodwin, Grandoni, Parter and Vassilevska
Williams~\cite[Lemma~4.5 in the full version]{bgpv17} reduced
preserving a single distance to preserving linearly many distances
without failures. Here we split the vertices of one shortest path
so that the same subgraph also handles a single vertex failure.

\begin{corollary}\label{cor:fault}
For fixed vertices \(s,t\) in a nonnegatively weighted digraph
there is a spanning subgraph with
\(O(n^{3/2-\gamma})\) arcs that preserves \(d(s,t)\) exactly
with no failure and after deletion of any one arc or any one vertex
other than \(s,t\). Each distance is compared with the distance in
\(G\) after the same deletion.
\end{corollary}

\begin{proof}
The cases \(s=t\) and \(d_G(s,t)=+\infty\) need no arcs. Otherwise
keep a simple shortest path \(P\) from \(s\) to \(t\).
Only failures on \(P\) matter. In an auxiliary graph remove the arcs
of \(P\) and split each vertex \(v\) of \(P\) into an exit copy
\(v^+\) with only outgoing arcs and an entry copy \(v^-\) with only
incoming arcs. Each remaining original arc has one copy, with the
same length. A walk from \(a^+\) to \(b^-\) projects to a walk
meeting \(P\) only at its endpoints.

Consider a failure on \(P\) for which \(t\) remains reachable.
The surviving prefix and suffix of \(P\) are disjoint.
On a shortest replacement path take its first vertex \(b\) on the
suffix and its last vertex \(a\) on the prefix before that visit.
The intervening segment has no internal vertex on \(P\). Even a
one-arc segment cannot use an arc of \(P\), since no surviving arc
of \(P\) goes directly from the intact prefix to the intact suffix.
The segment therefore gives an auxiliary walk from \(a^+\) to
\(b^-\). Conversely any shortest auxiliary path for this pair fits
between the intact prefix to \(a\) and suffix from \(b\) to \(t\).
The resulting walk avoids the failure and is no longer than the
replacement path, since these prefix and suffix segments are shortest
even in \(G\).

There are at most \(2n-3\) relevant failures and at most \(2n\)
auxiliary vertices. If the auxiliary demand set is empty, retain
just \(P\). Otherwise use~\eqref{eq:global} for the set of
auxiliary pairs, project the preserver back and add \(P\).
For \(N\) vertices and \(O(N)\) demands the second entry of the
minimum in~\eqref{eq:global} is \(O(N^{1-2\gamma}N^{1/2+\gamma})\).
The additive linear term covers small demand sets as well.
This gives the claimed bound. Unreachable distances remain infinite
by subgraph inclusion.
\end{proof}

\subsection{Minimum-cost common independent sets}\label{sec:matroid}

Liu~\cite[Theorems~1.1, 1.2 and~5.1]{liu26} obtained
\(O(k^{3/2})\) elements for weighted matroid intersection and
\(O(n^{3/2})\) arcs for rooted arborescences under one deletion.
The reduction bounds the latter size by \(n-1\) plus the directed
preserver size for \(n-1\) pairs on \(2n-2\) vertices.
We apply Theorem~\ref{thm:full} to Liu's split exchange graph
\cite[Lemma~2.1 and Section~3]{liu26}. Liu breaks ties by the
number of replacements. For the size bound it suffices to use
scalar costs and allow repeated labels. We give the argument in
full and make no claim on query time or the number of replacements.

\begin{corollary}\label{cor:matroid}
Let two matroids on a finite set \(E\) with real costs admit a common
independent set of size \(k\ge1\). One can retain
\(O(k^{3/2-\gamma})\) elements containing a minimum-cost such set
before and after any single element deletion, whenever feasible.
In particular, \(O(n^{3/2-\gamma})\) arcs suffice for minimum-cost
spanning arborescences from a fixed root under one arc deletion.
\end{corollary}

\begin{proof}
Truncate both matroids to rank \(k\) and fix an optimal common basis
\(B\). On vertex set \(B\), include an arc \(a\to b\) labeled \(e\)
for each \(e\notin B\) such that \(B-a+e\) is a basis of the first
matroid and \(B-b+e\) of the second. Its cost is \(c(e)-c(a)\).
Loops are allowed.

\emph{Cycles and deletions.}
For a simple directed cycle \(C\) of \(t\) arcs, average the incidence
vectors of the \(t\) first-matroid bases obtained by these
individual exchanges. The resulting
vector \(x\) is also the average for the second matroid, since the
tails and heads form the same multiset. Thus \(x\) is a convex
combination of common bases. Indeed, Edmonds's intersection
theorem~\cite[Theorem~(35)]{edmonds} gives integrality for the
intersection of the two independent-set polytopes. Since both
matroids have rank \(k\) and share a basis, the face maximizing
cardinality is the convex hull of the common basis vectors.

For completeness, we prove integrality on this face directly.
The average \(x\) lies in the
bounded polytope defined by \(y\ge0\), \(y(E)=k\) and
\(y(S)\le r_j(S)\) for both rank functions and all \(S\subseteq E\).
At a vertex \(y\) the tight rank rows span on the positive support,
since the other active constraints fix zero coordinates.
For each matroid the tight sets are closed under union and
intersection by submodularity. Take a maximal chain from
\(\varnothing\) to \(E\) among them. Every tight set is a union of
successive differences of the chain, since a set splitting a difference
would refine the chain by intersecting with the upper set and adjoining
the lower one. The two resulting partitions therefore still give
spanning rows, with integral block sums. View positive coordinates as
edges between their two blocks in a bipartite multigraph. A cycle
would give an alternating dependence among columns, so this is a
forest. Each leaf fixes its incident coordinate to an integer.
Removing it and subtracting this value from the opposite block sum
proves integrality by induction. Singleton rank inequalities give
\(y_e\le1\), so each vertex is a common basis vector. This gives
the claimed decomposition of \(x\).

The average excess cost at \(x\) over \(B\) is \(c(C)/t\), so cycles
have nonnegative cost. For \(f\) on \(C\), exactly one of the
\(t\) first-matroid exchanges removes \(f\). Thus \(1-x_f=1/t\),
so the common bases omitting \(f\) have total coefficient \(1/t\).
Each basis has nonnegative excess, so one omitting \(f\) has
excess at most \(c(C)\). Outside \(B\) and the labels on \(C\),
every coordinate of the average is zero. Hence this basis uses
only elements from their union, even if some labels repeat.

Conversely, given a common basis \(J\) omitting \(f\in B\), in each
matroid match \(J\setminus B\) bijectively to exchangeable elements
of \(B\setminus J\). For \(S\subseteq J\setminus B\), its neighbors
\(N(S)\) together with \(B\cap J\) span \(S\) by the fundamental
circuits of the elements of \(S\) with respect to \(B\).
Independence of \(S\cup(B\cap J)\) gives \(|N(S)|\ge|S|\).
Hall's theorem gives the matching. Pairing the two
matches for each label gives disjoint cycles covering \(B\setminus J\)
of total cost \(c(J)-c(B)\). The cycle through \(f\) costs at most
this much. Thus a cheapest cycle through \(f\), when one exists,
supplies enough labels for an optimum avoiding \(f\).

\emph{Preserving the cycles.}
Split each \(a\) into \(a^-,a^+\) joined by a zero-cost arc
\(a^-\to a^+\), and direct exchange arcs from plus to minus copies.
There are no negative cycles. Distances \(d\) from a new source with
zero-cost arcs to all vertices give nonnegative lengths
\(w(x,y)+d(x)-d(y)\) for every arc of cost \(w(x,y)\), without
changing the shortest paths. Discard the source. Apply
\eqref{eq:global} to the \(k\) pairs \((f^+,f^-)\) on \(2k\)
vertices. A simple path from the plus to the minus copy of \(f\)
projects to a simple cycle through \(f\), since each internal minus copy
must be followed by its plus copy. Conversely, every simple cycle
through \(f\) lifts to a simple path of the same original cost.
The potential changes all path costs for the pair by the same
amount, so a shortest simple path projects to a cheapest cycle.
Keep \(B\) and the labels of all retained exchange arcs.
Deletions outside \(B\) leave \(B\) intact.

For arborescences, discard loops and arcs into the root, and take
the graphic matroid of the underlying multigraph and the partition
matroid allowing one arc per head. Common sets of size \(n-1\) are
exactly the rooted spanning arborescences. For \(n=1\) or an initially
infeasible instance, no arcs are needed.
\end{proof}

\section*{Scope of the verification}

This manuscript was first released on December 28, 2026; the January 1,
2027 revision added Theorem~\ref{thm:multiscale} and
Lemma~\ref{lem:multiplicity}. Section~\ref{sec:multi} proves Lemma~\ref{lem:multiplicity} by
induction on the number of labels per vertex and derives
Theorem~\ref{thm:multiscale} by summing the multiplicity bounds.
The program \texttt{verify.py} checks the exponent identities
and tests the argument on finite models. It checks the two moves
for \(221{,}008\) choices of a key and a retained label. On products
of directed cubes it checks \(90\) transitions between nested balls
using local thresholds and the cubic bound from triple uniqueness.

The program also checks ownership and anchor inequalities on
small digraphs, rational bounds on the entropy constants and
the estimates for the switch probabilities. In a layered example
with sixteen labels it enumerates all \(4096\) cyclic triples,
checks the three pair marginals and recomputes the loads on
\(400\) arcs. Further examples test signed distances, roundtrips,
detours and exchange cycles in pairs of binary matroids.
The induction for arbitrary restrictions of the record table, the entropy selection argument
and the proof for arbitrary matroids are proved in general in the paper.

\section*{Formalization}

The accompanying Lean~4 archive
\begin{center}\small\texttt{weighted-directed-distance-preservers-75-68-lean4.tar.gz}\end{center}
{\emergencystretch=3em
formalizes the fifteen numbered results of this manuscript:
Theorem~\ref{thm:multiscale} (\nolinkurl{Preservers.multiscale}, covering
both the \(O(n^{75/68})\) bound and~\eqref{eq:general}),
Lemma~\ref{lem:multiplicity} (\nolinkurl{Preservers.multiplicity}),
Theorem~\ref{thm:full} (\nolinkurl{Preservers.full_pairs}),
Lemmas~\ref{lem:records}--\ref{lem:cycle}, and
Corollaries~\ref{cor:real}--\ref{cor:matroid}. The bounds in
Theorems~\ref{thm:multiscale} and~\ref{thm:full} hold simultaneously
for every inclusion-minimal exact distance preserver in their common
range. The archive's scope guide maps each statement to its formal
declaration and notes proof-level differences from the prose exposition
(ordered partner choices and finite comparison scales in the multiscale
argument, internal derivation of the intermediate geodesic, contact, and
stationarity hypotheses, and treating the matroid axioms as input
assumptions for general matroid intersection while proving them for
arborescences). The proofs depend only on \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}, and are independent
of \texttt{verify.py}. Subdirectory extraction and offline verification
instructions are documented in the repository \texttt{README.md}.
\par}

\section*{Author contributions and AI disclosure}

Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.


\clearpage
\begin{thebibliography}{99}
\raggedright

\bibitem{bodwin}
Greg Bodwin.
New results on linear size distance preservers.
\emph{SIAM Journal on Computing}, 50(2), 662--673, 2021.
\doi{10.1137/19M123662X}.
Numbering follows \href{https://arxiv.org/abs/1605.01106v4}{\nolinkurl{arXiv:1605.01106v4}}.

\bibitem{bodwinflow}
Greg Bodwin.
On the structure of unique shortest paths in graphs.
In \emph{Proceedings of the Thirtieth Annual ACM--SIAM Symposium
on Discrete Algorithms} (SODA), pp.~2071--2089, 2019.
\doi{10.1137/1.9781611975482.125}.
Numbering follows \href{https://arxiv.org/abs/1804.09745v3}{\nolinkurl{arXiv:1804.09745v3}}.

\bibitem{bgpv17}
Greg Bodwin, Fabrizio Grandoni, Merav Parter and Virginia Vassilevska Williams.
Preserving distances in very faulty graphs.
In \emph{44th International Colloquium on Automata, Languages, and
Programming} (ICALP), LIPIcs 80, pp.~73:1--73:14, 2017.
\doi{10.4230/LIPIcs.ICALP.2017.73}.
Full version \href{https://arxiv.org/abs/1703.10293v1}{\nolinkurl{arXiv:1703.10293v1}}.

\bibitem{bht}
Greg Bodwin, Gary Hoppenworth and Ohad Trabelsi.
Bridge girth: a unifying notion in network design.
In \emph{2023 IEEE 64th Annual Symposium on Foundations of Computer
Science} (FOCS), pp.~600--648, 2023. \doi{10.1109/FOCS57990.2023.00043}.
Numbering follows \href{https://arxiv.org/abs/2212.11944v4}{\nolinkurl{arXiv:2212.11944v4}}.

\bibitem{ce06}
Don Coppersmith and Michael Elkin.
Sparse sourcewise and pairwise distance preservers.
\emph{SIAM Journal on Discrete Mathematics}, 20(2), 463--501, 2006.
\doi{10.1137/050630696}.

\bibitem{edmonds}
Jack Edmonds.
Submodular functions, matroids, and certain polyhedra.
In \emph{Combinatorial Structures and Their Applications},
pp.~69--87. Gordon and Breach, New York, 1970.
Reprinted in M.~J\"unger, G.~Reinelt and G.~Rinaldi, editors,
\emph{Combinatorial Optimization --- Eureka, You Shrink!},
Lecture Notes in Computer Science 2570, pp.~11--26. Springer, 2003.
\doi{10.1007/3-540-36478-1_2}.

\bibitem{gp}
Naomi Green-Maimon and Merav Parter.
Distance preservers of nearly conjectured size.
Preprint submitted December~14, 2026.
\href{https://arxiv.org/abs/2612.23379v1}{\nolinkurl{arXiv:2612.23379v1}}.
\doi{10.48550/arXiv.2612.23379}.

\bibitem{hxx}
Gary Hoppenworth, Yinzhan Xu and Zixuan Xu.
New separations and reductions for directed hopsets and preservers.
In \emph{Proceedings of the 2025 Annual ACM--SIAM Symposium on
Discrete Algorithms} (SODA), pp.~4405--4443, 2025.
\doi{10.1137/1.9781611978322.150}.
Numbering follows \href{https://arxiv.org/abs/2411.08151v2}{\nolinkurl{arXiv:2411.08151v2}}.

\bibitem{liu26}
Yilin Liu.
Exact minimum-cost arborescences under a single arc failure.
Preprint, November~19, 2026.
\href{https://hexagonmath.org/2611.00665v1}{\nolinkurl{hexagon:2611.00665v1}}.

\end{thebibliography}
\end{document}